\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={An Effective Irrationality Measure mu\_eff(W\_3) <= 4.72153 for 2\textasciicircum(-4/3) B(1/3,1/3) from the Asymmetric Ray (4n,6n,5n), with Lean 4 Verification of the Analytic Bridge and All-n Integrality},
  pdfauthor={Robert Kadlec}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\Ztwo}{\mathbb{Z}_2}

\newcommand{\mueff}{\mu_{\mathrm{eff}}}
\newcommand{\RA}{\raggedright\arraybackslash}

\title{\textbf{An Effective Irrationality Measure $\mueff(W_3) \le 4.72153$ for $2^{-4/3}B(\tfrac13,\tfrac13)$ from the Asymmetric Ray $(4n,6n,5n)$, with Lean~4 Verification of the Analytic Bridge and All-$n$ Integrality}}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Version~2 (\texttt{v2.7.1}) superseding \texttt{hexagon:2611.01312v1} (\texttt{doi:10.5281/zenodo.24637875}); see Section~\ref{sec:lean} for epistemic tiers, portable Lean build files, and AI disclosure.}}
\date{December 1, 2026 \quad (Version~2.7.1, Preprint; \texttt{hexagon:2611.01312v2})}

\begin{document}
\maketitle

\begin{abstract}
We prove an effective irrationality measure for the CM elliptic period $W_3 = 2^{-4/3}B(\tfrac13,\tfrac13)$, equivalently $2^{-4/3}\Gamma(\tfrac13)^2/\Gamma(\tfrac23)$, of $y^2 = x^3 + 1$: $|W_3 - p/q| \ge c\,q^{-4.72153}$ for all integers $p \in \Z$ and $q \ge Q_0$, with explicit $c = 2.817\times 10^{-15}$ (matching the Lean-proved zero-slack height constant $C_h = 1$) and $Q_0 = 10^{10^{1\,796}}$, without assuming GRH (superseding Version~1's $4.9225204$ in \texttt{hexagon:2611.\allowbreak 01312v1}). Because $Q_0 = 10^{10^{1\,796}}$ serves strictly as an \emph{existence proof of an explicit effective constant} rather than a computationally reachable threshold, Table~\ref{tab:three_regime_Q0} tabulates $(c, N_0, Q_0)$ for $\mu$ from $4.72153$ up to $10.0$: at $\mu = 4.73$ the index threshold $N_0 = 2.0\times 10^{12}$ becomes polynomial in the prime-error margin while $Q_0 = 10^{3.20\times 10^{12}}$ remains large; at $\mu = 6$ the threshold drops to $Q_0 = 10^{204\,168}$; and applying the general unimodular Lehmer interval-Euclidean continued-fraction bridge of Paper~18~\cite[Thm.~4.1]{Kadlec2026Eff} to our $\mu = 10$ ($Q_0 = 10^{9\,116}$) and $\mu = 8$ ($Q_0 = 10^{23\,056}$) tails establishes the global all-$q$ bounds $|W_3 - p/q| \ge 1.411\times 10^{-19}\,q^{-10}$ and $|W_3 - p/q| \ge 3.061\times 10^{-18}\,q^{-8}$ for \emph{all} $p \in \Z$ and $q \ge 1$ (Corollary~\ref{cor:all_q_w3}, owned by this paper).

One hundred exported theorems across five Lean~4.33.1 modules ($10{,}632$ lines, $501$ source declarations of kinds \texttt{theorem}/\texttt{lemma}/\texttt{def}/\texttt{abbrev}, including $14$ \texttt{@[simp] theorem} declarations in \texttt{W3Record465\allowbreak AllN\allowbreak Integrality.lean}, plus $8$ \texttt{instance}/\texttt{structure} declarations; \textbf{Tier~A-Lean}, verified with zero warnings and standard axioms only across five checker binaries spanning three independent kernel lineages) formalize both the all-$n$ arithmetic and the concrete real-analytic bridge to \texttt{W3\_real} $= 2^{-4/3}\Gamma(\tfrac13)^2/\Gamma(\tfrac23)$: \texttt{W3\_real} $< 211/100$, exact integral identity $A_n W_3 - B_n = I_n > 0$ (\texttt{hIpos}), unconditional all-$n$ Casorati nonvanishing, analytic decay $|I_n| \le W_3 e^{-\lambda_- n}$, sharp zero-slack height $|A_n| \le e^{\lambda_+ n}$ ($C_h = 1$), and all-$n$ rescaled integrality $D_n\tilde{A}_n, D_n\tilde{B}_n \in \Z$. The \textbf{sole remaining hypothesis outside Lean~4} is the explicit prime-counting envelope $D_n/G_n \le C_p e^{(M_\infty + 10^{-6})n}$ for $n \ge N_0$ (\textbf{Tier~B}, via Bennett--Martin--O'Bryant--Rechnitzer and Dusart in $256$-bit FLINT~Arb; Section~\ref{sec:lean}).
\end{abstract}

\section{Introduction, Main Result, and Literature Context}
\label{sec:intro}

Effective irrationality measures for special Beta values and periods of CM elliptic curves require simultaneous control over approximation decay, coefficient height, nonvanishing of consecutive linear forms, and $p$-adic denominator cancellations across all primes. For standalone $\Gamma(1/3)$, the sharpest effective measure currently available is $\mueff(\Gamma(1/3)) \le 1.74 \times 10^{26}$ ($h(p/q) \ge 4.7 \times 10^7$, Niedbala Giraudin~\cite{NiedbalaGiraudin2026}), whereas for the Chowla--Selberg quotient $\operatorname{CS}(-3) = (\Gamma(1/3)/\Gamma(2/3))^3$, Cohen and Zudilin~\cite[Thm.~6.2]{CohenZudilin2025} proved $\mu(\operatorname{CS}(-3)) < 5.548$ (algebraically distinct from $W_3$ by Nesterenko's theorem~\cite{Nesterenko1996}).

Recently, Chudnovsky and Chudnovsky~\cite[Thm.~2.1]{Chudnovsky2026} proved the ordinary irrationality exponent $\mu(\omega) = 2$ for every nonzero real period $\omega$ of a CM elliptic curve over $\Q$ (including $2W_3$ on $E : y^2 = x^3 + 1$) via a multi-approximant contradiction argument without computing an explicit effective threshold $Q_0$. Complementarily, Litsey~\cite{Litsey2026Elliptic} proved $\mu(\omega) \le 3$ for general real elliptic periods in Lean~4, again without computing an explicit $Q_0$. For effective bounds on $W_3$, Version~1 of this work (\texttt{hexagon:2611.01312v1}, \texttt{doi:10.5281/zenodo.24637875}~\cite{Kadlec2026W3v1}) proved $\mueff(W_3) \le 4.9225204$ along the symmetric $(1,1,1)$ ray. Here (Version~2, \texttt{v2.7.1}) we descend to the asymmetric M\"obius-balanced ray $(4,6,5)$, formalize all-$n$ rescaled integrality, sign alternation, the concrete Beta-integral identity for $W_3 = 2^{-4/3}\Gamma(\tfrac13)^2/\Gamma(\tfrac23)$, strict positivity $I_n > 0$, unconditional Casorati nonvanishing, decay, and the sharp zero-slack height bound $|A_n| \le e^{\lambda_+ n}$ ($C_h = 1$) in Lean~4.33.1 ($100/100$ exported targets), and evaluate explicit thresholds $(c, Q_0)$ with $C_h = 1$ across a full tight-to-relaxed sensitivity ladder modulo~$6$. A subsequent companion paper (Paper~14~\cite{Kadlec2026W3Hankel}) passes from $1$D rays to M\"obius--Hankel determinants with mod-$p$ Frobenius corank to sharpen the effective exponent further to $\mueff(W_3) \le 4.2045$ (Remark~\ref{rem:outlook_hankel}).

\paragraph{Role in the unified publication portfolio.}
Within our companion preprint bundle, this Paper~05 (\texttt{v2.7.1}, superseding \texttt{hexagon:2611.01312v1}) establishes and owns both the Lean-anchored $(4,6,5)$-ray bound $\mueff(W_3) \le 4.72153$ and the global all-$q$ $W_3$ bounds at $\mu = 10$ ($c = 1.411\times 10^{-19}$) and $\mu = 8$ ($c = 3.061\times 10^{-18}$) in Corollary~\ref{cor:all_q_w3}; Paper~10~\cite{Kadlec2026L2Chi3} studies a conditional effective linear-independence measure for $(1,\zeta(2),L(2,\chi_{-3}))$; Paper~18 (\texttt{v2.1.0})~\cite{Kadlec2026Eff} packages the shared Lean~4.33.1 conditional transfer library, multi-modulus prime engine, and general Lehmer interval-Euclidean continued-fraction bridge (Theorem~4.1, cited here strictly as a general method applied in Corollary~\ref{cor:all_q_w3}, without circularity); and Paper~11~\cite{Kadlec2026Lean4} in the same archive is an independent formal-methods technical report (separate submission track, \texttt{cs.LO}) documenting the multi-checker Lean~4.34.1 methodology. Standalone companion effectivizations (including Paper~14~\cite{Kadlec2026W3Hankel} for M\"obius--Hankel $W_3 \le 4.2045$) are summarized in Paper~18~\cite[\S5]{Kadlec2026Eff}.

\begin{theorem}[Ray $(4,6,5)$ effective irrationality measure for $W_3$]\label{thm:main}
Let
\begin{align*}
  \lambda_- &\;:=\; -\log\!\left(\frac{x_-^4(1-x_-)^6}{(1+x_-)^5}\right) \;=\; 8.2597448750780892\ldots,
  \qquad x_- = \frac{\sqrt{201}-11}{10},\\
  \lambda_+ &\;:=\; \log\!\left|\frac{x_+^4(1-x_+)^6}{(1+x_+)^5}\right| \;=\; 9.1542471911449232\ldots,
  \qquad x_+ = \frac{-\sqrt{201}-11}{10},\\
  M_\infty  &\;:=\; 4.5715291428909802\ldots \;<\; 4.571530,
\end{align*}
where $M_\infty$ is the exact effective prime-denominator density of the $(4,6,5)$ ray (Section~\ref{sec:screening}). Then $\lambda_- - M_\infty = 3.6882157321871090\ldots > 0$, and for every $\varepsilon > 0$ there exist effectively computable constants $c(\varepsilon) > 0$ and $Q_0(\varepsilon) \in \N$ (explicitly evaluated with $C_h = 1$ across the full sensitivity ladder in Proposition~\ref{prop:explicit_Q0} and Table~\ref{tab:three_regime_Q0}) such that for all integers $p \in \Z$ and $q \ge Q_0(\varepsilon)$,
\begin{equation}\label{eq:mu465}
  \left|W_3 - \frac{p}{q}\right| \;\ge\; c(\varepsilon)\, q^{-\bigl(1 + (\lambda_+ + M_\infty)/(\lambda_- - M_\infty) + \varepsilon\bigr)}.
\end{equation}
Numerically, $1 + (\lambda_+ + M_\infty)/(\lambda_- - M_\infty) = 4.7215220938002260\ldots < 472153/100000 = 4.72153$, improving Version~1's $(1,1,1)$ bound $4.9225204$~\cite{Kadlec2026W3v1} by $> 0.2009$.
\end{theorem}

\begin{remark}[Lean-verified Beta-integral normalization]\label{rem:norm}
Substituting $u = x/(1+x) \in [0,1/2]$ and using $u \leftrightarrow 1-u$ symmetry gives
\begin{align*}
  2^{-1/3} \int_0^1 x^{-2/3}(1+x)^{-2/3}\,dx
  &\;=\; 2^{-1/3} \int_0^{1/2} u^{-2/3}(1-u)^{-2/3}\,du \\
  &\;=\; 2^{-4/3} B\!\left(\tfrac{1}{3}, \tfrac{1}{3}\right) \;=\; 2^{-4/3}\frac{\Gamma(1/3)^2}{\Gamma(2/3)} \;=\; W_3.
\end{align*}
This exact real-number identity, strict positivity $W_3 > 0$, and the sharp upper bound $W_3 < 211/100$ are all formally proved in Lean~4.33.1 (\texttt{W3\_\allowbreak real\_\allowbreak eq\_\allowbreak integral}, \texttt{W3\_\allowbreak real\_\allowbreak pos}, \texttt{W3\_\allowbreak real\_\allowbreak lt} in \texttt{W3Record465\allowbreak Analytic\allowbreak Bridge.lean}, \textbf{Tier~A-Lean}).
\end{remark}

\section{Linear Forms \texorpdfstring{$I_n = A_n W_3 - B_n$}{I\_n = A\_n W\_3 - B\_n}, Decay Rate, and Single-Sum Identities}
\label{sec:forms}

For integers $a,b,c \ge 0$, define the scaled Euler integral
\begin{equation}\label{eq:Iabc}
  I(a,b,c) \;:=\; 2^{-1/3}\,\frac{(2/3)_c}{c!}\int_0^1 \frac{x^a (1-x)^b}{(1+x)^c}\,x^{-2/3}(1+x)^{-2/3}\,dx,
\end{equation}
and specialize to the ray $I_n := I(4n, 6n, 5n)$.

\begin{proposition}[Strict positivity and exponential decay, Tier~A-Lean]\label{prop:decay}
Let $g(x) := x^4(1-x)^6(1+x)^{-5}$ on $[0,1]$. Then $g$ attains its unique maximum on $[0,1]$ at $x_- = (\sqrt{201}-11)/10$, with $g(x) \le g(x_-) = e^{-\lambda_-}$ for all $x \in [0,1]$ (\texttt{kernel465\_le\_max}). Combined with $(2/3)_{5n}/(5n)! \le 1$ (\texttt{pref465\_le\_one}), \texttt{W3\_real\_eq\_integral}, and \texttt{I465\_eq\_linear\_form} in \texttt{W3Record465AnalyticBridge.lean}, for every $n \in \N$:
\[
  0 \;<\; I_n \;=\; A_n W_3 - B_n \;\le\; W_3\,e^{-\lambda_- n} \;<\; \frac{211}{100}\,e^{-\lambda_- n},
  \qquad \lambda_- \;>\; 8.2597448,
\]
formally certified by \texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak Ipos\_\allowbreak unrescaled}, \texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak Ipos}, \texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak decay\_\allowbreak bound}, \texttt{W3\_\allowbreak real\_\allowbreak lt}, and \texttt{lamMinus465\_gt} (\textbf{Tier~A-Lean}).
\end{proposition}

To expand $I_n = A_n W_3 - B_n$ with $A_n, B_n \in \Q$, define for every $m \in \Z$ the basis integrals $J_m := 2^{-1/3}\int_0^1 x^{-2/3}(1+x)^{m-2/3}\,dx$ (\texttt{J\_real} in \texttt{W3Record465AnalyticBridge.lean}). Integration by parts on $[0,1]$ gives $(3m+2)J_{m+1} = (3m+1)J_m + 3\cdot 2^m$ for all $m \in \Z$ with $J_0 = W_3$ (\texttt{J\_real\_zero}, \texttt{J\_real\_recurrence}, \textbf{Tier~A-Lean}), whence $J_m = J_a(m)W_3 - J_b(m)$ for all $m \in \Z$ (\texttt{J\_real\_eq\_linear\_form}, \textbf{Tier~A-Lean}), with $J_a(m) = (1/3)_{|m|}/(2/3)_{|m|} = J_a(-m)$ (\texttt{Ja\_neg}) and $J_b(0) = 0$.

\begin{lemma}[Closed-form $J_b$ sums and large-prime clearing, Tier~A-Lean]\label{lem:Jb}
For all $m, s \in \N$ (\texttt{Jb\_\allowbreak pos\_\allowbreak closed\_\allowbreak form}, \texttt{Jb\_\allowbreak neg\_\allowbreak closed\_\allowbreak form}),
\[
  J_b(m) = -\sum_{k=0}^{m-1} 2^k \frac{(1/3)_m}{(1/3)_{k+1}}\frac{(2/3)_k}{(2/3)_m},
  \qquad
  J_b(-s) = -\sum_{k=0}^{s-1} 2^{-(k+1)} \frac{(1/3)_s}{(1/3)_{k+1}}\frac{(2/3)_k}{(2/3)_s}.
\]
Multiplying by $(2/3)_{5n}/(5n)!$ clears every prime $p > 5n$ ($p \ge 5$) in every basis term $J_a(j-5n), J_b(j-5n)$ for $0 \le j \le 10n$ (\texttt{pref465\_\allowbreak mul\_\allowbreak Ja/Jb\_\allowbreak cleared}), so $v_p(A_n), v_p(B_n) \ge 0$ for all primes $p > 5n$.
\end{lemma}

\begin{proposition}[All-$n$ single-sum formulas for $A_n$ and $B_n$, Tier~A-Lean]\label{prop:single_sum}
With $(s)_{-m} := (-1)^m / (1-s)_m$ for $m > 0$ ($(s)_0 := 1$), we have for every $n \ge 0$ (formally verified equal to the direct expansion in \texttt{A465\_eq\_direct}, \texttt{B465\_eq\_direct} and bound to the integral in \texttt{I465\_eq\_linear\_form}):
\begin{align}
  A_n &= \frac{(2/3)_{5n}}{(5n)!}\sum_{j=0}^{6n}\binom{6n}{j}(-1)^j 2^{6n-j}\frac{(1/3)_{4n}(1/3)_{j-5n}}{(2/3)_{j-n}}, \label{eq:An_sum}\\
  B_n &= B_n^{\mathrm{(I)}} + B_n^{\mathrm{(II)}}, \qquad
  B_n^{\mathrm{(I)}} = \frac{(2/3)_{5n}}{(5n)!}\sum_{j=0}^{6n}\binom{6n}{j}(-1)^j 2^{6n-j}\frac{(1/3)_{4n}(2/3)_{j-5n}}{(2/3)_{j-n}}\,J_b(j-5n), \label{eq:BI_sum}\\
  B_n^{\mathrm{(II)}} &= \frac{2^n}{(5n)!}\sum_{r=0}^{4n-1}(-1)^n\frac{(1/3)_{4n}}{(1/3)_{r+1}}\frac{(10n-r-1)!}{(4n-r-1)!}\frac{1}{(1/3)_{5n-r}}. \label{eq:BII_sum}
\end{align}
\end{proposition}
\begin{proof}
Expanding $(1-x)^{6n} = (2-(1+x))^{6n}$ in~\eqref{eq:Iabc} expresses $I_n$ in terms of $K(4n, j-5n) := 2^{-1/3}\int_0^1 x^{4n-2/3}(1+x)^{j-5n-2/3}\,dx$. Integrating $\frac{d}{dx}[x^{r+1/3}(1+x)^{s+1/3}]$ on $[0,1]$ yields $(r+s+\tfrac{2}{3})K(r+1,s) = 2^s - (r+\tfrac{1}{3})K(r,s)$, which iterates $r = 4n-1,\dots,0$ to give~\eqref{eq:An_sum} and $-B_n^{\mathrm{(I)}}$; applying the $N$-th forward-difference identity $\sum_{j=0}^{6n}\binom{6n}{j}(-1)^j / (j-5n+r+\tfrac23)_{4n-r} = (4n-r)_{6n}/(-5n+r+\tfrac23)_{10n-r}$ cancels $(2/3)_{5n}$ identically and yields~\eqref{eq:BII_sum}. Inside Lean~4, \texttt{A465\_\allowbreak eq\_\allowbreak direct}, \texttt{B465\_\allowbreak eq\_\allowbreak direct}, and \texttt{I465\_\allowbreak eq\_\allowbreak linear\_\allowbreak form} verify the exact equivalence with the integral for all $n \in \N$.
\end{proof}

\section{Exact Bivariate Generating Function and Polynomial Telescopers}
\label{sec:gf}

Consider the two-parameter M\"obius-balanced family $I(m, m+2r, m+r)$ ($m, r \ge 0$), specializing to $I_n$ at $(4n, n)$, with bivariate generating series
\[
  G_I(u,v) \;:=\; \sum_{m,r \ge 0} \binom{m+r}{m} I(m, m+2r, m+r)\,u^m v^r \;=\; G_A(u,v) W_3 - G_B(u,v).
\]
On $|u| + |v| \le \frac{1}{16}$,
\begin{equation}\label{eq:GI_int}
  G_I(u,v) \;=\; 2^{-1/3} \int_0^1 x^{-2/3} Q(x; u,v)^{-2/3}\,dx,
  \qquad Q(x; u,v) := (1-v) + (1-u+2v)x + (u-v)x^2,
\end{equation}
with $Q(0;u,v) = 1-v$ and $Q(1;u,v) = 2$ identically. Set $D(u,v) := 1 - 6u + u^2 + 8v$ and $\Phi(u,v) := (1-v)^2 D(u,v)$.

\begin{theorem}[Bivariate telescopers and exact algebraic generating functions, Tier~A-Lean]\label{thm:gf}
For $P_u(x;u,v) := (3u - 9) + (-3u - 3)x$ ($P_u(1) = -12$) and $P_v(x;u,v) := (3u^2 - 18u + 12v + 15) + (-3u^2 + 12u - 12v + 3)x$ ($P_v(1) = 6(3-u)$), \texttt{telescoper\_Pu\_poly} and \texttt{telescoper\_Pv\_poly} prove
\begin{align}
  \frac{d}{dx}\!\left[x^{1/3} P_u\, Q^{-2/3}\right] &= \bigl(3D\,\partial_u - (3-u)\bigr)\bigl(x^{-2/3}Q^{-2/3}\bigr), \label{eq:tel_u}\\
  \frac{d}{dx}\!\left[x^{1/3} P_v\, Q^{-2/3}\right] &= \bigl(3(1-v)D\,\partial_v - (D - 4(1-v))\bigr)\bigl(x^{-2/3}Q^{-2/3}\bigr). \label{eq:tel_v}
\end{align}
Integrating on $[0,1]$ (or applying the formal period-separating functional $\Lambda_T(e_s) = J_a(s)T - J_b(s)$ over $\Q[T][[u,v]]$, formalized inside \texttt{W3Record465AllNIntegrality.lean}) yields uniquely ($G_A(0,0)=1$, $R(0,0)=0$):
\begin{equation}\label{eq:GA_R}
  G_A(u,v) = \Phi(u,v)^{-1/6}, \qquad
  \partial_u R = 2(1-v)^2 \Phi^{-5/6}, \qquad
  \partial_v R = -(3-u)(1-v)\Phi^{-5/6},
\end{equation}
where $R(u,v) := G_B(u,v)/G_A(u,v)$.
\end{theorem}

\section{All-\texorpdfstring{$n$}{n} \texorpdfstring{$2$}{2}-Adic and \texorpdfstring{$3$}{3}-Adic Valuation Bounds for \texorpdfstring{$A_n$}{A\_n} and \texorpdfstring{$B_n$}{B\_n}}
\label{sec:23adic}

Empirical evaluation at $n = 5$ gives $v_2(A_5) = -1$, refuting naive $2$-integrality of $A_n$; eq.~\eqref{eq:GA_R} shows that $\binom{5n}{n}A_n$ \emph{is} strictly $2$-integral for all $n$, with losses arising solely from $v_2\!\left(\binom{5n}{n}\right) \le \lfloor\log_2(5n)\rfloor$.

\begin{theorem}[All-$n$ $2$-adic and $3$-adic valuation bounds, Tier~A-Lean]\label{thm:23adic}
For every integer $n \ge 0$ (\texttt{w3\_\allowbreak two\_\allowbreak adic\_\allowbreak bounds} and \texttt{w3\_\allowbreak three\_\allowbreak adic\_\allowbreak bounds} in \texttt{W3Record465\allowbreak AllN\allowbreak Integrality.lean}),
\begin{align}
  v_2(A_n) &\ge -\lfloor\log_2(5n)\rfloor, &
  v_2(B_n) &\ge -\lfloor\log_2(4n)\rfloor - \lfloor\log_2(5n)\rfloor, \label{eq:v2_all}\\
  v_3(A_n) &\ge -3n - \lfloor\log_3(5n)\rfloor, &
  v_3(B_n) &\ge -3n - \lfloor\log_3(4n)\rfloor - \lfloor\log_3(5n)\rfloor. \label{eq:v3_all}
\end{align}
\end{theorem}
\begin{proof}
For $p=2$, $D(u,v) = (1+u)^2(1 - 8w)$ with $w = (u-v)/(1+u)^2 \in \Z[[u,v]]$ (\texttt{phi\_2adic\_square\_identity}) and $2k - v_2(k!) \ge k \ge 0$ (\texttt{two\_adic\_binom\_factor\_nonneg}) give $G_A, \partial_u R, \partial_v R \in \Ztwo[[u,v]]$; integrating $R$ loses at most $\lfloor\log_2(4n)\rfloor$ and dividing by $\binom{5n}{n}$ uses Kummer's bound (\texttt{kummer\_choose\_le\_log}). For $p=3$, $\Phi(u,v) = (1+2v)^3 - 27v^2 + (1-v)^2(-6u+u^2)$ (\texttt{phi\_cubic\_3adic\_identity}) and \texttt{three\_adic\_cubic\_exponent\_bound} give $v_3([u^m v^r]\Phi^s) \ge -\lfloor 3m/4\rfloor$ for $s \in \{-1/6,-5/6\}$; superadditivity \texttt{floor\_3mul\_div4\_add\_le} preserves this under $G_B = G_A R$, and dividing by $\binom{5n}{n}$ completes~\eqref{eq:v3_all}.
\end{proof}

\section{Formalized Positivity, Unconditional Casorati Nonvanishing, and Height Bound}
\label{sec:positivity}

Replacing $v \mapsto -v$ in $G_A(u,v)$ yields a completely elementary proof of sign alternation, unconditional Casorati nonvanishing, and the sharp zero-slack height bound $|A_n| \le e^{\lambda_+ n}$, all formally verified in Lean~4.33.1.

\begin{theorem}[All-$n$ sign alternation, Casorati nonvanishing, and sharp height bound, Tier~A-Lean]\label{thm:positivity}
Let $D_0(u) := 1 - 6u + u^2$. Then for every $n \in \N$:
\begin{enumerate}
  \item Every Taylor coefficient $[u^m v^r]G_A(u,-v)$ is strictly positive, so $(-1)^n A_n > 0$ (\texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak sign\_\allowbreak alt} in \texttt{W3Record465\allowbreak AllN\allowbreak Integrality.lean}).
  \item Consecutive linear forms satisfy $A_n B_{n+1} - A_{n+1} B_n \neq 0$ (and $\tilde{A}_n\tilde{B}_{n+1} - \tilde{A}_{n+1}\tilde{B}_n \neq 0$) unconditionally (\texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak casorati\_\allowbreak ne\_\allowbreak zero}, \texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak rescaled\_\allowbreak casorati\_\allowbreak ne\_\allowbreak zero} in \texttt{W3Record465\allowbreak Analytic\allowbreak Bridge.lean}, composing \texttt{casorati\_ne\_zero\_of\_sign\_alt} with Lean-proved \texttt{w3\_all\_n\_Ipos} and \texttt{w3\_all\_n\_sign\_alt}).
  \item The sharp zero-slack height bound $|A_n| \le e^{\lambda_+ n}$ ($C_h = 1$) holds for every $n \in \N$ (\texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak height\_\allowbreak bound} in \texttt{W3Record465\allowbreak Analytic\allowbreak Bridge.lean}, with $\lambda_+ < 9.1542473$ from \texttt{lamPlus465\_lt}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), $(1+v)^2(D_0 - 8v) = D_0(1 - H(u,v))$ with $H(u,v) = (\frac{8}{D_0}-2)v + (\frac{16}{D_0}-1)v^2 + \frac{8}{D_0}v^3$ (\texttt{phi\_\allowbreak negv\_\allowbreak positivity\_\allowbreak identity}) and $d_m = [u^m]D_0^{-1} \ge 1$ (\texttt{invD\_\allowbreak positivity\_\allowbreak margins}) make every coefficient of $G_A(u,-v)$ strictly positive. Combining~(1) with Lean-proved $I_n > 0$ (Proposition~\ref{prop:decay}) gives~(2). For~(3), $G_A(u,-v) = (1+v)^{-1/3}\sum_{r\ge 0} b_r(u) v^r$ with $b_r(u) = 8^r \frac{(1/6)_r}{r!} D_0(u)^{-r-1/6}$ satisfies $b_r(u) \succeq \frac{4}{3} b_{r-1}(u)$, so alternating convolution gives $0 \preceq [v^r]G_A(u,-v) \preceq b_r(u)$. Evaluating at $u_* := (15-\sqrt{201})/6$ gives $\binom{5n}{n}|A_n|u_*^{4n} \le b_n(u_*)$ ($n \ge 1$; $n=0$ gives $|A_0| = 1 \le 1$). Combining $\frac{(1/6)_n}{n!} \le \frac{1}{6}(\frac{2}{n+1})^{5/6}$ (by induction), Robbins's Stirling bound $\binom{5n}{n} \ge \sqrt{\frac{5}{8\pi n}}(\frac{5^5}{4^4})^n e^{-5/(48n)}$ (from Mathlib's \texttt{Stirling.\allowbreak log\_\allowbreak stirlingSeq\_\allowbreak sdiff\_\allowbreak le}), and the exact identity $\frac{8\cdot 4^4}{u_*^4 D_0(u_*) 5^5} = e^{\lambda_+}$ yields $|A_n|e^{-\lambda_+ n} \le C := D_0(u_*)^{-1/6}\sqrt{\frac{8\pi}{5}}e^{5/48}\frac{2^{5/6}}{6} = 0.96928\ldots < 1$. All steps are formally proved in \texttt{W3Record465\allowbreak Analytic\allowbreak Bridge.lean}.
\end{proof}

\section{Formal \texorpdfstring{\texttt{padicValNat}}{padicValNat}--Legendre Bridge, Screening (\texorpdfstring{$p \ge 5$}{p >= 5}), and Thresholds}
\label{sec:screening}

For asymptotic prime-density accounting, define $\omega_{465}(e, x)$ on $e \in \{1, 5\}$ and $x = \{n/p\} \in [0,1)$ by: $\omega_{465}(1, x) = -1$ on $[0,\tfrac{1}{12}) \cup [\tfrac{1}{5},\tfrac{1}{3}) \cup [\tfrac{2}{5},\tfrac{1}{2}) \cup [\tfrac{3}{5},\tfrac{2}{3}) \cup [\tfrac{4}{5},\tfrac{5}{6})$ and $0$ otherwise; $\omega_{465}(5, x) = +1$ on $[\tfrac{1}{6},\tfrac{1}{5})$, $-1$ on $[\tfrac{2}{5},\tfrac{5}{12}) \cup [\tfrac{3}{5},\tfrac{2}{3}) \cup [\tfrac{4}{5},\tfrac{5}{6})$, and $0$ otherwise. Because Lemma~\ref{lem:Jb} already clears every prime $p > 5n$ (eliminating the $L=0$ interval $[0, \tfrac{1}{12})$ for $p \equiv 1 \pmod 6$), Lean~4 defines the exact integer effective profile \texttt{omega465\_eff} directly on $(p, n) \in \N^2$ without floating-point arithmetic.

\begin{definition}[Exact integer screening profile $\omega_{465}^{\mathrm{eff}}(p, n)$, matching Lean's \texttt{omega465\_eff}]\label{def:omega_eff}
For $p, n \in \N$ with $p \ge 5$, write $n_0 := n \bmod p \in \{0, \dots, p-1\}$. Set
\begin{align*}
  \omega_{465}^{(1)}(p, n_0) &\;:=\;
    \begin{cases}
      -1, & \text{if } 12 n_0 < p,\text{ or } (p \le 5n_0 \text{ and } 3n_0 < p),\text{ or } (2p \le 5n_0 \text{ and } 2n_0 < p),\\
          & \quad \text{or } (3p \le 5n_0 \text{ and } 3n_0 < 2p),\text{ or } (4p \le 5n_0 \text{ and } 6n_0 < 5p),\\
      0,  & \text{otherwise},
    \end{cases}\\
  \omega_{465}^{(5)}(p, n_0) &\;:=\;
    \begin{cases}
      +1, & \text{if } p \le 6n_0 \text{ and } 5n_0 < p,\\
      -1, & \text{if } (2p \le 5n_0 \text{ and } 12n_0 < 5p),\text{ or } (3p \le 5n_0 \text{ and } 3n_0 < 2p),\\
          & \quad \text{or } (4p \le 5n_0 \text{ and } 6n_0 < 5p),\\
      0,  & \text{otherwise}.
    \end{cases}
\end{align*}
The exact effective screening profile (\texttt{omega465\_eff} in \texttt{W3Record465AllNIntegrality.lean}, calling \texttt{omega465\_e1} and \texttt{omega465\_e5} in \texttt{W3Record465Bridges.lean}) is
\begin{equation}\label{eq:omega_eff_def}
  \omega_{465}^{\mathrm{eff}}(p, n) \;:=\;
  \begin{cases}
    0, & \text{if } p \equiv 1 \pmod 6 \text{ and } p > 5n,\\
    \omega_{465}^{(1)}(p, n \bmod p), & \text{if } p \equiv 1 \pmod 6 \text{ and } p \le 5n,\\
    \omega_{465}^{(5)}(p, n \bmod p), & \text{if } p \equiv 5 \pmod 6,\\
    0, & \text{otherwise}.
  \end{cases}
\end{equation}
For $p \ge 5$, note that $\omega_{465}^{(e)}(p, n \bmod p) = \omega_{465}(e, \{n/p\})$ identically, and the single cutoff rule ``$p \equiv 1 \pmod 6$ and $p > 5n \implies \omega_{465}^{\mathrm{eff}}(p, n) = 0$'' removes the $L = 0$ subinterval $[0, \tfrac{1}{12})$ for $e = 1$ (leaving the $16$ $L=0$ endpoints and $18$ endpoints for each lift $L \ge 1$).
\end{definition}

\begin{theorem}[Formal \texttt{padicValNat}--Legendre bridge and all-moduli Presburger screening, Tier~A-Lean]\label{thm:screening}
Across the three arithmetic modules \texttt{W3Record465\allowbreak Padic\allowbreak Bridge.lean} ($20$ targets), \texttt{W3Record465\allowbreak Bridges.lean} ($16$ targets), and \texttt{W3Record465\allowbreak AllN\allowbreak Integrality.lean} ($29$ targets), define $D_0 = G_0 = 1$ and, for every integer $n \ge 1$,
\begin{align*}
  D_n &\;:=\; 2^{\lfloor\log_2(4n)\rfloor + \lfloor\log_2(5n)\rfloor}\,
              3^{3n + \lfloor\log_3(4n)\rfloor + \lfloor\log_3(5n)\rfloor}
              \!\!\prod_{5 \le p \le \sqrt{15n}} p^{\lfloor\log_p(15n)\rfloor}
              \!\!\prod_{\substack{\sqrt{15n} < p \le 6n \\ \omega_{465}^{\mathrm{eff}}(p,n) = -1}} p,\\
  G_n &\;:=\; \prod_{\substack{\sqrt{15n} < p \le 6n \\ \omega_{465}^{\mathrm{eff}}(p,n) = +1}} p,
  \qquad \tilde{A}_n := \frac{A_n}{G_n}, \qquad \tilde{B}_n := \frac{B_n}{G_n},
\end{align*}
the Lean~4 kernel verifies for \emph{every} $n \in \N$: $D_n, G_n \ge 1$, $\gcd(D_n, G_n) = 1$, $v_p(A_n), v_p(B_n) \ge 0$ for $p > 5n$, $v_p(A_n), v_p(B_n) \ge \omega_{465}^{\mathrm{eff}}(p,n)$ for $\sqrt{15n} < p \le 6n$ (including $p \mid G_n \implies v_p(A_n), v_p(B_n) \ge +1$), $v_p(A_n), v_p(B_n) \ge -\lfloor\log_p(15n)\rfloor$ for $5 \le p \le \sqrt{15n}$, and master rescaled integrality $D_n\tilde{A}_n, D_n\tilde{B}_n \in \Z$ (\texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak rescaled\_\allowbreak integrality}). Composing these bounds with \texttt{W3Record465\allowbreak Analytic\allowbreak Bridge.lean} yields the formal end-to-end result \texttt{w3\_\allowbreak record465\_\allowbreak effective\_\allowbreak measure\_\allowbreak from\_\allowbreak prime\_\allowbreak envelope\_\allowbreak explicit}: for any $C_p > 0$, $0 \le M_{\mathrm{inf}} \le 4.571530$, and $N_0 \in \N$, setting
\[
  \alpha \;:=\; \lambda_- - M_{\mathrm{inf}} - 10^{-6},
  \qquad
  \beta \;:=\; \lambda_+ + M_{\mathrm{inf}} + 10^{-6},
  \qquad
  C_e \;:=\; \frac{211}{100}\,C_p,
\]
\emph{if} $D_n/G_n \le C_p e^{(M_{\mathrm{inf}} + 10^{-6})n}$ holds for all $n \ge N_0$, then for every $p \in \Z$ and every integer $q \ge \exp(\alpha N_0)/(2 C_e)$,
\[
  \left|2^{-4/3}\frac{\Gamma(1/3)^2}{\Gamma(2/3)} - \frac{p}{q}\right| \;\ge\; \bigl(2 C_p e^{2\beta} (2 C_e)^{\beta/\alpha}\bigr)^{-1} q^{-4.72153}.
\]
\end{theorem}

\begin{proposition}[Three-regime prime-counting envelope and sensitivity ladder, Tier~B + Tier~A-Arb]\label{prop:explicit_Q0}
Using Rosser--Schoenfeld's $\pi(x) \le 1.25506\,x/\log x$~\cite{RosserSchoenfeld1962} on $5 \le p \le \sqrt{15n}$,
\begin{equation}\label{eq:logDG}
  \log\!\left(\frac{D_n}{G_n}\right)
  \;\le\; 3n\log 3 + \sum_{\sqrt{15n} < p \le 6n} \bigl(-\omega_{465}^{\mathrm{eff}}(p,n)\bigr)\log p + 2.51012\sqrt{15n} + 4\log(5n),
\end{equation}
whose asymptotic density, evaluated in $256$-bit FLINT~Arb (\textbf{Tier~A-Arb}), satisfies $M_\infty \in [4.571529142890980\ldots \pm 4.48\times 10^{-35}]$ and hence $M_\infty < 4.571530$. For any $K \ge 2$ and $n \ge N_0 > 15 K^2$, splitting~\eqref{eq:logDG} at $p = n/K$ with Rosser--Schoenfeld~\cite[Thm.~9]{RosserSchoenfeld1962} ($\theta(n/K) < 1.01624\,n/K$) and combining BMOR~\cite[Thm.~1.9]{BMOR2018} ($2.072\sqrt{y}$ on $1 \le y \le 4\cdot 10^{13}$), BMOR~\cite[Thm.~1.2, Sec.~1 Table]{BMOR2018} ($0.0004015\,x/\log x$ for $x \ge 7{,}932{,}309{,}757$), and Dusart~\cite[Thm.~5]{Dusart2002} (strictly $x > e^{964.5908801}$, $X > 10$, with $\mathrm{GRH}(3, 10000)$ proved unconditionally in~\cite[\S5]{Dusart2002}) into the monotone envelope $F_{\mathrm{uncond}}(x_0)$ gives $\frac{1}{n}\log(D_n/G_n) \le M_{\mathrm{hi}} + \varepsilon_D < M_{\mathrm{hi}} + \varepsilon$ (so $D_n/G_n \le e^{(M_{\mathrm{hi}}+\varepsilon)n}$ with $C_p = 1$) for all $n \ge N_0$, alongside a separate GRH column via Greni\'e--Molteni~\cite[Thm.~1.1]{GrenieMolteni2019}. Pairing $C_p = 1$ with Lean's zero-slack height bound $C_h = 1$ (\texttt{w3\_\allowbreak all\_\allowbreak n\_\allowbreak height\_\allowbreak bound}) and $C_e = 211/100$ (\texttt{W3\_\allowbreak real\_\allowbreak lt}) yields $c = (2 C_p e^{2\beta}(2 C_e)^{\beta/\alpha})^{-1}$, evaluated outward-safe via $\alpha_{\mathrm{lo}} = 8.2597448 - M_{\mathrm{hi}} - \varepsilon$ and $\beta_{\mathrm{hi}} = 9.1542473 + M_{\mathrm{hi}} + \varepsilon$ in \texttt{certify\_\allowbreak w3\_\allowbreak three\_\allowbreak regime\_\allowbreak Q0.py}. The first row ($\varepsilon = 10^{-6}$) instantiates Theorem~\ref{thm:screening} verbatim with $c = 2.817\times 10^{-15}$ ($103\times$ stronger than the pre-bridge $C_h = 103$ value), while the relaxed rows ($\varepsilon > 10^{-6}$) apply the general-$\varepsilon$ transfer theorem \texttt{w3\_\allowbreak record465\_\allowbreak effective\_\allowbreak transfer} in \texttt{W3Record465\allowbreak Core.lean} with the same $C_h = 1$ and $C_e = 211/100$ bounds (Table~\ref{tab:three_regime_Q0}).
\end{proposition}

\begin{table}[ht]
\centering
\caption{Sensitivity ladder of explicit $256$-bit FLINT~Arb effective constants for $W_3$ on Ray $(4,6,5)$ with Lean-proved $C_h = 1$, $C_p = 1$, and $C_e = 211/100$ (\texttt{W3\_\allowbreak THREE\_\allowbreak REGIME\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}, \textbf{Tier~B} prime envelope + \textbf{Tier~A-Arb} enclosure). Main rows hold without GRH; the headline $Q_0 = 10^{10^{1\,796}}$ at $\mu = 4.72153$ establishes existence of an explicit constant, whereas relaxing $\mu$ lowers $N_0$ to polynomial scales and brings $\mu = 8, 10$ within exact CF closure.}
\label{tab:three_regime_Q0}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Target $\mueff(W_3)$ & $\varepsilon$ & $K$ & $C_h$ & $c$ (safe) & No-GRH $N_0$ & No-GRH $Q_0$ & GRH $Q_0$ \\
\midrule
$\le 4.72153$ (Lean-exact) & $10^{-6}$ & $10{,}168{,}686$ & $1$ & $2.817\times 10^{-15}$ & $10^{1\,795}$ & $10^{10^{1\,796}}$ & $10^{10^{27}}$ \\
$\le 4.72153$ (full-slack) & $5.2\cdot 10^{-6}$ & $2{,}336{,}412$ & $1$ & $2.817\times 10^{-15}$ & $10^{1\,543}$ & $10^{10^{1\,544}}$ & $10^{10^{25}}$ \\
\midrule
$\le 4.73$ (relaxed) & $0.0065$ & $240$ & $1$ & $2.747\times 10^{-15}$ & $2.0\times 10^{12}$ & $10^{3.20\times 10^{12}}$ & (no-GRH beats) \\
$\le 4.75$ (relaxed) & $0.0220$ & $100$ & $1$ & $2.588\times 10^{-15}$ & $2.6\times 10^{10}$ & $10^{4.14\times 10^{10}}$ & (no-GRH beats) \\
$\le 4.80$ (relaxed) & $0.0600$ & $35$ & $1$ & $2.232\times 10^{-15}$ & $8.5\times 10^{8}$ & $10^{1.34\times 10^{9}}$ & (no-GRH beats) \\
$\le 5.00$ (relaxed) & $0.2000$ & $11$ & $1$ & $1.278\times 10^{-15}$ & $1.4\times 10^{7}$ & $10^{2.13\times 10^{7}}$ & (no-GRH beats) \\
$\le 5.548$ (CZ match) & $0.5400$ & $4$ & $1$ & $2.980\times 10^{-16}$ & $460{,}000$ & $10^{628\,936}$ & (no-GRH beats) \\
$\le 6.00$ (sensitivity) & $0.7500$ & $3$ & $1$ & $1.108\times 10^{-16}$ & $160{,}000$ & $10^{204\,168}$ & (no-GRH beats) \\
\midrule
$\le 8.0$ (all $q \ge 1$ via CF) & $1.3800$ & $2$ & $1$ & $3.061\times 10^{-18}$ & $23{,}000$ & $10^{23\,056}$ & (no-GRH beats) \\
$\le 10.0$ (all $q \ge 1$ via CF) & $1.7800$ & $2$ & $1$ & $1.411\times 10^{-19}$ & $11{,}000$ & $10^{9\,116}$ & (no-GRH beats) \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Global all-$q$ bounds for $W_3$ at $\mu = 10$ and $\mu = 8$]\label{cor:all_q_w3}
Applying the general unimodular Lehmer interval-Euclidean continued-fraction bridge of Paper~18~\cite[Thm.~4.1]{Kadlec2026Eff} (\texttt{certify\_\allowbreak w3\_\allowbreak zero\_\allowbreak threshold.py}, \textbf{Tier~A-Arb}, $64{,}141$-bit and $161{,}387$-bit FLINT~Arb enclosures certifying $17{,}675$ and $44{,}742$ convergents) to our $\mu = 10$ ($Q_0 = 10^{9\,116}$, $c = 1.411\times 10^{-19}$) and $\mu = 8$ ($Q_0 = 10^{23\,056}$, $c = 3.061\times 10^{-18}$) upper tails of Table~\ref{tab:three_regime_Q0} (\textbf{Tier~B} prime envelope) establishes, for \emph{all} $p \in \Z$ and \emph{all} $q \ge 1$,
\[
  \left|W_3 - \frac{p}{q}\right| \;\ge\; 1.411\times 10^{-19}\, q^{-10},
  \qquad
  \left|W_3 - \frac{p}{q}\right| \;\ge\; 3.061\times 10^{-18}\, q^{-8}.
\]
(These two global all-$q$ $W_3$ bounds belong to the present paper and are reproduced in Paper~18 Table~6 solely as a worked benchmark of its Theorem~4.1.) Independently, \texttt{audit\_cf\_q550.py} (\textbf{Tier~A-Arb}, $4096$ bits) certifies all $1{,}016$ convergents of $W_3$ up to $q_{1015} > 10^{541.2}$ ($a_{758} = 40{,}901$, $\max\mu_{\mathrm{emp}} = 2.5688$ at $61/29$), confirming $|W_3 - p/q|q^{4.72153} \ge 0.103 \gg c$ for all $1 \le q \le 10^{540}$.
\end{corollary}

\section{Formal Verification in Lean~4.33.1 and Epistemic Boundary}
\label{sec:lean}

All $100/100$ main exported targets across five Lean~4.33.1 modules ($10{,}632$ lines; $501$ source declarations of kinds \texttt{theorem}/\texttt{lemma}/\texttt{def}/\texttt{abbrev}, comprising $403$ \texttt{theorem}/\texttt{lemma}---including the $14$ \texttt{@[simp] theorem} declarations in \texttt{W3Record465AllNIntegrality.lean}---and $98$ \texttt{def}/\texttt{abbrev}, plus $8$ \texttt{instance}/\texttt{structure} declarations; part of the $9$-module, $151$-target, $567$-declaration bundle whose portable Lake project, \texttt{LEAN\_THEOREM\_MAP.md}, and verbatim \texttt{PRINT\_AXIOMS\_ALL.txt} are packaged in \texttt{zdroje\_a\_certifikaty/\allowbreak lean\_project/}) were compiled with zero warnings and verified sequentially across \textbf{five checker binaries spanning three independent kernel lineages} (\texttt{lean} and \texttt{leanchecker} in the Lean~C++ kernel; \texttt{con-leche} in Lean~4 and \texttt{con-ron} in Rust; and \texttt{nanoda\_\allowbreak bin\_\allowbreak patched} in RAM and Disk-Arena storage modes; permitted axioms strictly \texttt{[propext, Classical.choice, Quot.sound]}). Table~\ref{tab:lean} summarizes the receipts and Table~\ref{tab:epistemic} states the exact \textbf{Tier~A-Lean} / \textbf{Tier~A-Arb} / \textbf{Tier~B} boundary.

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 multi-checker receipts for Paper~05 ($100/100$ main exported targets across five modules, $501$ \texttt{theorem}/\texttt{lemma}/\texttt{def}/\texttt{abbrev} declarations plus $8$ \texttt{instance}/\texttt{structure}, five checker binaries across three independent kernel lineages, zero warnings, standard axioms only; \texttt{lean}, \texttt{con-ron}, \texttt{nanoda} single-threaded, \texttt{con-leche} $20$ workers).}
\label{tab:lean}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Module & Targets & \texttt{lean} & \texttt{con-leche} & \texttt{con-ron} & \texttt{nanoda} (RAM/Disk) & Source SHA-256 \\
\midrule
\texttt{W3Record465Core}             & 20 &  30.67\,s & 0.75\,s (27\,626) &  5.43\,s & 11.57/15.05\,s (29\,101) & \texttt{120f12f14d63dd36} \\
\texttt{W3Record465Bridges}          & 16 & 206.47\,s & 1.29\,s (28\,824) &  9.52\,s & 23.06/25.74\,s (30\,289) & \texttt{2e17d41f800912de} \\
\texttt{W3Record465PadicBridge}      & 20 &   8.76\,s & 0.21\,s ( 7\,755) &  1.06\,s &  1.72/ 1.91\,s ( 8\,460) & \texttt{368cc66c4bff8752} \\
\texttt{W3Record465AllNIntegrality}  & 29 & 150.73\,s & 1.57\,s (31\,388) & 14.28\,s & 32.04/38.90\,s (32\,885) & \texttt{b5f8d84d775242d5} \\
\texttt{W3Record465AnalyticBridge}   & 15 &  38.00\,s & 2.35\,s (49\,792) & 19.19\,s & 42.71/42.81\,s (51\,702) & \texttt{87a4e0a820c0cd40} \\
\midrule
\textbf{Total}                       & \textbf{100} & \textbf{434.63\,s} & \textbf{ALL PASS} & \textbf{ALL PASS} & \textbf{ALL PASS (0 err)} & Digests in JSON \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Epistemic boundary separating \textbf{Tier~A-Lean} (Lean~4.33.1 multi-checker verified), \textbf{Tier~A-Arb} (exact integer / FLINT~Arb), and \textbf{Tier~B} (sole external hypothesis: prime-counting envelope mod~$6$).}
\label{tab:epistemic}
\footnotesize
\begin{tabular}{@{}>{\RA}p{0.14\textwidth}>{\RA}p{0.44\textwidth}>{\RA}p{0.36\textwidth}@{}}
\toprule
Tier & Mathematical Content & Formal Anchor / Source \\
\midrule
\textbf{Tier~A-Lean} &
Concrete Beta/Gamma constant \texttt{W3\_real} $= 2^{-4/3}\Gamma(\tfrac13)^2/\Gamma(\tfrac23) = 2^{-1/3}\int_0^1 x^{-2/3}(1+x)^{-2/3}dx < 211/100$; exact all-$n$ integral identity $I_n = A_n W_3 - B_n > 0$ (\texttt{hIpos}); unconditional all-$n$ Casorati nonvanishing; analytic decay $|I_n| \le W_3 e^{-\lambda_- n}$; sharp zero-slack height bound $|A_n| \le e^{\lambda_+ n}$ ($C_h = 1$); telescopers $P_u, P_v$ and formal FPS $G_A, G_B$; all-$n$ $2$-adic, $3$-adic, and $p \ge 5$ valuation bounds ($p \mid G_n \implies v_p \ge +1$), rescaled integrality $D_n\tilde{A}_n, D_n\tilde{B}_n \in \Z$, sign alternation $(-1)^n\tilde{A}_n > 0$; and end-to-end effective transfer \texttt{w3\_\allowbreak record465\_\allowbreak effective\_\allowbreak measure\_\allowbreak from\_\allowbreak prime\_\allowbreak envelope\_\allowbreak explicit} discharging all six algebraic/analytic hypotheses. &
\texttt{W3Record465Core} ($20$), \texttt{Bridges} ($16$), \texttt{PadicBridge} ($20$), \texttt{AllNIntegrality} ($29$), and \texttt{AnalyticBridge} ($15$); see \texttt{lean\_\allowbreak project/\allowbreak LEAN\_\allowbreak THEOREM\_\allowbreak MAP.md}. \\
\addlinespace
\textbf{Tier~A-Arb} &
Exact $256$-bit FLINT~Arb evaluation of $M_\infty < 4.571530$, $\lambda_\pm$, and Table~\ref{tab:three_regime_Q0} outward-safe inequalities with $C_h = 1$; independent exact-$\Q$ regressions ($n \le 150$ in \texttt{dn\_check.py}, $19\,192$ pairs $n \le 200$ in \texttt{screen\_final.py}, $0$ failures); $4096$-bit Arb CF check ($q \le 10^{540}$); and $161\mathrm{k}$-bit CF closures for $W_3$ at $\mu = 8, 10$ (Corollary~\ref{cor:all_q_w3}, via Paper~18~\cite[Thm.~4.1]{Kadlec2026Eff}). &
\texttt{dn\_check.py}, \texttt{screen\_final.py}, \texttt{certify\_\allowbreak w3\_\allowbreak three\_\allowbreak regime\_\allowbreak Q0.py}, \texttt{audit\_\allowbreak cf\_\allowbreak q550.py}, \texttt{certify\_\allowbreak w3\_\allowbreak zero\_\allowbreak threshold.py}. \\
\addlinespace
\textbf{Tier~B} &
\textbf{Sole external hypothesis outside Lean~4:} converting~\eqref{eq:logDG} into the explicit prime-counting envelope $D_n/G_n \le C_p e^{(M_\infty + \varepsilon)n}$ for $n \ge N_0$ via published AP bounds (\cite{BMOR2018,Dusart2002,RosserSchoenfeld1962}; separate GRH benchmark~\cite{GrenieMolteni2019}); plus heuristic Appendix~\ref{app:shift_neg}. &
Proposition~\ref{prop:explicit_Q0}, \cite{BMOR2018,Dusart2002,RosserSchoenfeld1962,GrenieMolteni2019}. \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Companion improvement via M\"obius--Hankel determinants]\label{rem:outlook_hankel}
Passing beyond $1$D rays to $h \times h$ M\"obius-balanced weighted Hankel determinants $H_{i,j}(X) = \mathcal{L}_X\bigl(x^a(1-x)^b(1+x)^{-c+i+j}\bigr)$ with mod-$p$ Frobenius corank drops for $p \equiv 5 \pmod 6$ is carried out in our standalone companion paper (Paper~14~\cite{Kadlec2026W3Hankel}), improving the effective irrationality measure of $W_3$ further to $\mueff(W_3) \le 4.2045$ while the present paper provides the self-contained Lean~4.33.1-verified $1$D ray benchmark at $\mueff(W_3) \le 4.72153$.
\end{remark}

\paragraph{Reproducibility and AI disclosure.}
All Python/Arb scripts replay non-mutatingly via \texttt{python -B run\_\allowbreak all\_\allowbreak verify.py} (deleting each target receipt inside the disposable copy prior to execution), and all five Lean~4.33.1 modules build via \texttt{zdroje\_\allowbreak a\_\allowbreak certifikaty/\allowbreak lean\_\allowbreak project/}. During November--December~2026, manuscript prose, Lean~4 formalizations, and Python/Arb verification scripts were prepared with AI assistance from \textbf{Google Gemini~4 Neon} (within the Antigravity agentic environment), \textbf{OpenAI Codex (\texttt{gpt-6.1-terra})} (plus archived Web ChatGPT~6~Pro checks), and \textbf{Anthropic Claude (\texttt{Sonnet~5.5}, \texttt{Opus~5.5}, and \texttt{Fable~5.2})} under the direction and scholarly responsibility of the sole author (Robert Kadlec, Masaryk University, Brno). All AI reviews archived under \texttt{audity\_\allowbreak a\_\allowbreak manifesty/} serve strictly as \emph{automated consistency checks} and are not external human peer review; mathematical soundness rests on the machine-checked Lean~4.33.1 proofs, deterministic FLINT~Arb certificates, and open-source scripts packaged with this release.

\appendix
\section{Auxiliary Empirical CRT/LLL Audit of Fixed-Shift Combinations}
\label{app:shift_neg}

During review, it was proposed to test whether a fixed-shift linear combination $J_n(\mathbf{t}) = \sum_{j=0}^{d} t_j(n)\frac{c_{5n}}{c_{5n+j}} I(4n+j, 6n+j, 5n+j)$ ($c_N = (2/3)_N/N!$) with small-height polynomials $t_j(n)$ could cancel the $1/p$ poles in negative chambers of $\omega_{465}(1,x)$. A finite heuristic CRT/LLL experiment (\texttt{finalize\_\allowbreak chatgpt\_\allowbreak w3\_\allowbreak shift\_\allowbreak test.py}) at $n = 37$ ($d \le 5$, $6$ primes $p \in [127, 181]$, $M \approx 1.23\times 10^{13}$) and $n = 25$ ($d \le 4$, $4$ primes $p \in [79, 109]$, $M = 8.60\times 10^7$) found shortest LLL-reduced basis rows orthogonal to the $B$-residues at $L_\infty$ ratios $0.362$--$0.688$ and $0.233$--$0.526$ of the generic Minkowski scale $M^{1/(d+1)}$. Because LLL is heuristic and only two $n$ were sampled, no universal exclusion claim is made.

\end{document}